\documentclass[10pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Ordered roots and cubic monodromy on rank-one critical curves},
  pdfauthor={Taejun Kim}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\PP}{\mathbf P}
\newcommand{\CC}{\mathbf C}
\newcommand{\QQ}{\mathbf Q}
\newcommand{\cO}{\mathcal O}
\newcommand{\cK}{\mathcal K}
\newcommand{\cL}{\mathcal L}
\newcommand{\cR}{\mathcal R}
\newcommand{\cE}{\mathcal E}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\Std}{Std}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\HD}{HD}
\DeclareMathOperator{\Cone}{Cone}
\title[Ordered roots and cubic monodromy]{Ordered roots and cubic monodromy\\
on rank-one critical curves}
\author{Taejun Kim}
\date{}
\begin{document}
\begin{abstract}
We study rank-one Hessian singularities in general families of
surfaces of degree at least three in fixed projective three-space.
The coefficients are sections of a globally generated big line bundle
on a smooth connected projective complex fivefold. The marked
singularities form a smooth connected curve. The cubic on the Hessian
kernel defines a simply branched triple cover with full symmetric
monodromy. Allowing roots to coincide lets us apply the Fulton--Hansen
theorem to prove connectedness of the cover of all six orderings.
We compute the branch count and the genera of all three curves.
\end{abstract}
\maketitle

\section{The critical curve and its covers}

A rank-one Hessian at a surface singularity singles out a plane, its
kernel. Which permutations of the three roots of the cubic on this
plane occur as the singularity moves along a curve?

Let \(B\) be a smooth connected projective complex fivefold and \(A\)
a globally generated big line bundle on \(B\). Fix \(Z=\PP(W)\) with
\(\dim W=4\), using the lines convention, and \(d\ge3\).
For \(F\in S=H^0(B\times Z,\cL)\), where \(\cL=A\boxtimes\cO_Z(d)\),
write \(F_x\) for its restriction over \(x\in B\).
Mark \(z\in\Pi\subset Z\), with \(\Pi\) a plane. The critical scheme
\(C=C_F\) consists of triples \((x,z,\Pi)\) satisfying
\[
 j^1_zF_x=0,\qquad
 \operatorname{Hess}_z(F_x)(T_z\Pi,T_z Z)=0 .
\]
All jets are vertical. The first condition makes the Hessian intrinsic.
Together the conditions give \(\operatorname{ord}_z(F_x|_\Pi)\ge3\).
The cubic term \(\kappa\) defines the root scheme
\(\Gamma\subset\PP_C(\cK)\), where \(\cK_{(x,z,\Pi)}=T_z\Pi\).
Over the distinct-root locus \(C^\circ\), the six orderings form a
second cover.

\begin{theorem}\label{thm:main}
For general \(F\in S\), \(C\) is a nonempty smooth connected projective
curve. The Hessian has rank one with kernel \(\cK\) throughout \(C\).
The cubic \(\kappa\) is nowhere zero and has no triple root.

The smooth connected curve \(\Gamma\) is finite flat of degree three
over \(C\), with nonempty simple branching and geometric monodromy
\(S_3\). The normalization \(Y\) of \(C\) in the cover of orderings
over \(C^\circ\) is a connected \(S_3\)-Galois cover of degree six.
It has three points of index two with transposition inertia over each
branch value and is unramified elsewhere.

Put \(\lambda=c_1(A)\), \(D=\int_B\lambda^5\),
\(T=\int_B c_1(K_B)\lambda^4\) and \(q=d-2\).
The genus \(g=g(C)\) and the number \(b\) of branch values satisfy
\begin{align}
 2g-2 &= 20q^2(7q+6)T+8q(238q^2+147q-18)D, \label{eq:g}\\
 b &=16q(98q^2+21q-30)D. \label{eq:b}
\end{align}
\end{theorem}

Here \emph{general} means in a nonempty Zariski open subset of the
specified space of sections. The theorem concerns the fixed product
\(B\times Z\). Put \(V=H^0(Z,\cO_Z(d))\), so \(S=H^0(B,A)\otimes V\).

\subsection*{Relation to earlier work}
Kerner computes classes of hypersurface strata with the singular
point retained \cite[Appendix C]{Kerner}. His \(D_4\) and \(D_5\)
polynomials specialize to the classes of the marked curve and its
branch divisor after forgetting the plane, as we check in
Section~\ref{sec:germs}. These classes alone do not determine how the
six orderings fit together over the curve. Locally the orderings are
described by the splitting algebra of a monic polynomial \cite{EL}.
Our contribution is to prove smoothness and connectedness of the
entire ordered curve in this family, down to \(d=3\) and without
requiring \(A\) to be ample. Smoothness controls collisions of the
roots. Connectedness then forces full monodromy.

\subsection*{Method and scope}
In Section~\ref{sec:incidence} we impose a single factorization
condition of constant codimension, even when two directions coincide.
The locus of forms admitting a marking has codimension four in
\(\PP(V)\), explaining the choice of a fivefold. The product supplies a
coefficient map to this fixed \(\PP(V)\) for the Fulton--Hansen argument.
A nontrivial \(\PP^3\)-bundle need not supply such a target.
Section~\ref{sec:local} derives simple ramification from smoothness
of the ordered curve. Section~\ref{sec:degrees} computes the invariants
and specifies the jet conditions under which the theorem holds for
linear subsystems.

For the complete system, Proposition~\ref{prop:germs} proves that
\(C\) embeds in \(B\) and that the marked germs have type \(D_4\)
off the branch divisor and \(D_5\) on it.
Section~\ref{sec:examples} illustrates the formulas on projective
space and its blowup. In Section~\ref{sec:char}, Proposition~\ref{prop:char}
compares the deck action on cohomology with its modification through
the sign character using the Chevalley--Weil multiplicities.

\section{A single incidence for all orderings}\label{sec:incidence}

\subsection*{The nine conditions on a marked surface}
Write \(Q=\operatorname{Fl}(1,3;W)\) for the flags
\(\ell\subset U\subset W\) representing \(z=[\ell]\in\Pi=\PP(U)\).
It is the divisor of class \(h+\eta\) in \(Z\times\PP(W^*)\),
where \(h,\eta\) are the hyperplane classes. We suppress pullbacks
and write \(\cO_Q(i,j)=\cO_Q(ih+j\eta)\). The sequence
\[
 0\longrightarrow\cK=\Hom(\ell,U/\ell)\longrightarrow T_Z|_Q
 \longrightarrow\cR=\Hom(\ell,W/U)\longrightarrow0
\]
gives \(\cR=\cO_Q(1,1)\) and \(c_1(\cK)=3h-\eta\).

Put \(r=\dim\PP(V)\). At any \(z\in Z\), homogenizing the twenty
affine monomials of degree at most three gives all third jets, even
for \(d=3\). A section of \(A\) nonzero at \(x\) gives the same
freedom vertically in \(S\).

The homogeneous Hessian of \(f\in V\) takes values in
\(\Sym^2W^*\otimes\cO_Z(q)\). At \([1:0:0:0]\) its entries
\(00,0i,ij\) are the affine value, first and second derivatives
multiplied by \(d(d-1),d-1,1\), respectively, for \(i,j>0\).
Thus it records exactly the second jet. The marked condition allows
just the line \((U^\perp)^2\otimes\cO_Z(q)\), where \(U^\perp\)
is the tautological line on \(\PP(W^*)\). In particular \(C\) is
the zero scheme on \(B\times Q\) of the induced section of
\(\cE=A\boxtimes J\), with
\begin{equation}\label{eq:jets}
 0\longrightarrow\cO_Q(q,-2)\longrightarrow
 \Sym^2 W^*\otimes\cO_Q(q,0)\longrightarrow J\longrightarrow0,
 \qquad \operatorname{rk}J=9 .
\end{equation}

\subsection*{Three further conditions for an ordering}
On the kernel of \(V\otimes\cO_Q\twoheadrightarrow J\), restriction
to the plane followed by the cubic term gives a surjection to
\(\Sym^3\cK^*\otimes\cO_Z(d)\). Indeed, for the ideal \(I\) of
the marked point section in the family of planes the term is the
class modulo \(I^4\) in \(I^3/I^4=\Sym^3\cK^*\), with the indicated
twist. This construction is intrinsic, and varying the third jet
with second jet fixed proves surjectivity.

Let \(P=\PP_Q(\cK)\) and \(R=P\times_Q P\times_Q P\).
Each factor adds one dimension to \(\dim Q=5\), so \(\dim R=8\).
At an ordered triple of lines \(L_i\subset\cK\), require the
cubic to belong to
\begin{equation}\label{eq:product}
 \Ann(L_1)\Ann(L_2)\Ann(L_3)\otimes\cO_Z(d)
 \ \subset\ \Sym^3\cK^*\otimes\cO_Z(d).
\end{equation}
Each annihilator is a line in \(\cK^*\). Multiplication of their
generators is nonzero in every fibre, so the product is a subbundle
of rank one. The quotient has rank three even on the diagonals,
where separate evaluations at the three lines would lose conditions.

\subsection*{The image in coefficient space}
Pull the kernel of \(V\otimes\cO_Q\to J\) back to \(R\) and let
\(\mathcal W\) be the kernel of its surjection onto the rank-three
quotient just constructed. Then
\[
 \mathcal I=\PP_R(\mathcal W)\subset R\times\PP(V),\qquad
 \operatorname{rk}\mathcal W=\dim V-9-3\ge8 .
\]
This incidence of ordered factorizations is smooth, irreducible
and projective of dimension \(8+r-12=r-4\). Its image under
\(\nu:\mathcal I\to\PP(V)\) consists of all forms admitting a marking,
since every binary cubic factors and zero belongs to every product line.

This image has codimension exactly four. Homogenize
\(w^2+u^2v+v^3\) to degree \(d\) in an affine chart. Its gradient
\((2uv,u^2+3v^2,2w)\) vanishes only at the origin in that chart.
There the Hessian determines a unique plane and the cubic has six
orderings. Hence the local fibre dimension of \(\nu\) at any of
these markings is zero, regardless of singularities at infinity.
The fibre dimension inequality gives \(\dim\nu(\mathcal I)=r-4\).

\subsection*{Connectedness after pullback to the fivefold}
Global generation of \(A\) makes \(S\to A_x\otimes V\) surjective.
At a fixed \(x\), the condition \(F_x\equiv0\) therefore imposes
\(\dim V>5\) independent equations. Since \(B\) is proper of dimension five,
the incidence projects to a proper closed subset of \(S\).
Thus a general \(F\) gives a subline
\(A^{-1}\subset V\otimes\cO_B\) and a morphism
\[
 \phi_F:B\longrightarrow\PP(V),\qquad x\longmapsto[F_x],
 \qquad \phi_F^*\cO(1)=A .
\]
Since \(A\) is generated and big, \(D>0\). A smaller image would
give \(D=0\) by pulling back five general hyperplanes. In particular
\(\dim\phi_F(B)=5\), even if \(\phi_F\) contracts curves.

For \(F\) without zero fibres, define \(Y_F=B\times_{\PP(V)}\mathcal I\).
This scheme of ordered factorizations is the inverse image of the
diagonal under
\[
 B\times\mathcal I\xrightarrow{\ \phi_F\times\nu\ }
 \PP(V)\times\PP(V).
\]
The source is projective and irreducible, since \(B\) is smooth
and connected and \(\mathcal I\) is irreducible. The image has
dimension \(5+(r-4)=r+1\). Thus \(\phi_F(B)\) and \(\nu(\mathcal I)\)
meet by the projective dimension theorem, and \(Y_F\) is nonempty.
Since \(r+1>r\), the diagonal theorem of Fulton and Hansen
\cite{FH} gives connectedness of \(Y_F\)
(see also \cite[Theorem~3.3.6]{Lazarsfeld}).
Keeping only the first direction and then forgetting it gives
surjections \(Y_F\to\Gamma\to C\), by factorization over \(\CC\).
Consequently all three schemes are nonempty and connected.

\subsection*{Smoothness before removing the discriminant}
Allow \(F\) to range over all of \(S\), including sections with
zero fibres. The same jet surjections give \(9\) and \(12\)
independent linear conditions on \(S\) for a fixed flag and
for a fixed flag with three ordered directions, respectively.
The two universal schemes are therefore kernel bundles over
\(B\times Q\) and \(B\times R\), smooth of dimension \(\dim S+1\).
The fibre of the first scheme over \(F\) is \(C\).
When no \(F_x\) vanishes identically, the second fibre is
scheme-theoretically \(Y_F\). Indeed, on \(B\times R\) the composite
\[
 A^{-1}\longrightarrow V\otimes\cO_{B\times R}
 \longrightarrow (V\otimes\cO_{B\times R})/\mathcal W
\]
vanishes precisely on the pullback of \(\PP_R(\mathcal W)\).
Nonemptiness on this open set gives dominance over \(S\).
By generic smoothness, \(C\) and \(Y_F\) are smooth projective curves
for general~\(F\).

Rank zero would force the entire second jet to vanish, ten
conditions over the eight-dimensional \(B\times Z\) before choosing
a plane. The corresponding incidence has dimension \(\dim S-2\).
In the four-dimensional space of binary cubics the cone of pure
cubes including zero has dimension two. By surjectivity onto the
cubics, its inverse image in the universal critical curve has
dimension \(\dim S-1\). Both images in \(S\) are closed by properness
of \(B\times Z\) and \(B\times Q\), respectively. Thus general \(F\)
avoids both loci, and the rank-one Hessian determines a unique plane.

\section{Three roots and six orderings}\label{sec:local}

Fix a general \(F\) as in Section~\ref{sec:incidence}. Near each point
of \(C\), move infinity off the roots and divide
by the leading coefficient. The cubic becomes a monic polynomial
\(p(w)\), so \(\Gamma\to C\) is finite flat of degree three.
In this chart the line condition \eqref{eq:product} is exactly the
coefficient identity
\[
 p(w)=(w-w_1)(w-w_2)(w-w_3).
\]
Indeed the leading coefficient fixes the scalar of proportionality.
This is the splitting algebra construction
\cite[\S1.7 and Proposition~1.10]{EL}.
First adjoin \(w_1\) by \(p(w_1)=0\), then \(w_2\) by the monic
quadratic \(p(w)/(w-w_1)\). The remaining linear factor determines
\(w_3\). Division by monic polynomials works over any base algebra,
so these successive adjunctions represent the same scheme even at
coincident roots. The basis \(w_1^i w_2^j\), \(0\le i<3\),
\(0\le j<2\), shows that \(Y_F\to C\) is finite flat of degree six.
Both covers are \'etale at distinct roots.

\subsection*{At a repeated root}
Over the completed local ring \(\CC[[s]]\) of \(C\), the simple
root lifts uniquely to \(r(s)\) by Hensel's lemma. Write
\[
 p(w)=(w-r(s))Q_2(w),\qquad Q_2(w)=w^2+a_1w+a_0,\qquad
 \delta=a_1^2-4a_0 .
\]
Then \(\operatorname{disc}(p)=Q_2(r(s))^2\delta\), where
\(Q_2(r(s))\) is a unit. There are three choices for
the slot of the simple root. In that slot the quadratic is a unit,
so the root must equal its unique lift. Cancelling its monic factor
shows that the other roots have sum \(-a_1\) and product \(a_0\).
Writing the two roots as \((-a_1\pm t)/2\) gives the completed local ring
\begin{equation}\label{eq:local}
 \CC[[s,t]]/(t^2-\delta(s)).
\end{equation}
Smoothness of \(Y_F\) forces \(\delta\notin(s^2)\), since otherwise
the tangent space would have dimension two. Thus \(\delta\) is a
uniformizer. In particular the discriminant cannot vanish identically
on the smooth connected curve \(C\). Completing the square with
\(t=2w+a_1\) gives the
same ring for \(\Gamma\) at the double root. At the simple root
\(\Gamma\) is \'etale. This proves smoothness of \(\Gamma\) and
shows that every discriminant zero is simple. We prove that zeros
exist in Section~\ref{sec:degrees}.

\subsection*{The six sheets and the two actions}
Label the roots near a branch value so that \(1,2\) collide and
\(3\) stays simple. A small loop swaps \(1\) and \(2\). Writing
an ordering as a word, the loop exchanges the members of each pair
\[
 (312,321),\qquad (132,231),\qquad (123,213).
\]
Each pair specializes to one point of \(Y_F\), distinguished by the
slot of \(3\), with fibre ring \(\CC[t]/(t^2)\) by \eqref{eq:local}.
Thus the fibre lengths are \(2,1\) on \(\Gamma\) and \(2,2,2\)
on \(Y_F\).

Now \(C^\circ\) is the complement of a finite set.
By \eqref{eq:local}, every point over a discriminant zero
lies in the closure of the distinct orderings. Since \(Y_F\) is finite
over \(C\) and smooth, it is the normalization \(Y\) in this cover.
Removing finitely many points from a smooth connected curve leaves
it connected. Thus the monodromy group on the three roots acts
transitively on the six orderings over \(C^\circ\). An element fixing
an ordering fixes each root. The orbit therefore has the order of
the group, forcing the group to be \(S_3\).

On an ordering \(\alpha:\{1,2,3\}\xrightarrow{\sim}\Gamma_c\)
a monodromy permutation \(m\) acts on values by \(\alpha\mapsto m\circ\alpha\).
The commuting deck action on slots
\(\sigma\alpha=\alpha\circ\sigma^{-1}\) extends to \(Y\)
and makes \(Y\to C\) Galois. Each of the three points over a
discriminant zero has index two, with inertia swapping the equal
slots. For a transposition \(\tau\), evaluation in its fixed slot
identifies \(Y/\langle\tau\rangle\) with \(\Gamma\) over \(C^\circ\),
hence over \(C\) by normality.

\section{Genus and branch degree}\label{sec:degrees}

Set \(a=\lambda+qh\) and write \(E_C=\int_C E\) for a divisor
class. By \eqref{eq:jets},
\[
 c(\cE)=\frac{(1+a)^{10}}{1+a-2\eta},\qquad
 c_1(\cE)=9a+2\eta,\qquad
 [C]=c_9(\cE)=\sum_{j=0}^3(2\eta)^j a^{9-j}.
\]
Here \(C\) has the expected codimension nine. The last equality
follows by expanding in \(2\eta/(1+a)\) and using \(\eta^4=0\).
The nonzero Hessian on \(C\) trivializes the allowed line with its
base twist \(A\boxtimes\cO_Q(q,-2)\). Thus \(2\eta=a\) on \(C\).

Let \(\pi:B\times Q\to B\times Z\) forget the plane.
Multiplication by the incidence class \(h+\eta\) and integration
over \(\PP(W^*)\) give \(\pi_*\eta^2=1\) and \(\pi_*\eta^3=h\).
Consequently
\begin{equation}\label{eq:push}
 \pi_*[C]=4a^7+8ha^6 .
\end{equation}
Extracting the coefficients of \(h^3\) and \(h^2\) gives
\(P_q\lambda^4\) and \(U_q\lambda^5\), respectively, where
\[
 P_q=4\binom73 q^3+8\binom62 q^2=20q^2(7q+6),\qquad
 U_q=4\binom72 q^2+8\binom61 q=12q(7q+4).
\]
In particular \((K_B)_C=P_q T\), \(\lambda_C=P_qD\),
\(h_C=U_qD\) and \(a_C=2\eta_C=(P_q+qU_q)D\).

\subsection*{Adjunction}
The incidence divisor has \(K_Q=-3(h+\eta)\).
Adjunction on the zero scheme of \(\cE\) yields
\[
 2g-2=(K_B+9a-3h-\eta)_C
     =P_qT+\bigl[\tfrac{17}{2}(P_q+qU_q)-3U_q\bigr]D,
\]
which expands to \eqref{eq:g}.

\subsection*{The discriminant}
On \(C\) we have \(\kappa\in H^0(C,\Sym^3\cK^*\otimes\cL|_C)\).
For a product of three linear forms the discriminant is the
product of the squares of their pairwise wedges. It has degree four
in the cubic and takes values in
\(\cL^4\otimes(\det\cK^*)^6\) on \(C\).
Since \(c_1(\cL)=a+2h\) and \(c_1(\cK^*)=\eta-3h\), the reduced
branch divisor \(E_{\rm br}\) has class
\begin{equation}\label{eq:branch}
 [E_{\rm br}]=(4a-10h+6\eta)|_C=(7a-10h)|_C .
\end{equation}
Thus
\[
 b=\bigl[7P_q+(7q-10)U_q\bigr]D
   =16q(98q^2+21q-30)D>0 .
\]
Indeed \(q\ge1\), so the last parenthesis is at least \(89\).
In particular \(b=1424D\) in degree three. This completes the
proof of Theorem~\ref{thm:main}. \qed

For an independent check of the determinant sign, put
\(l=c_1(\cL|_C)\), \(k=c_1(\cK|_C)\) and
\(\zeta=c_1(\cO(1))\) on \(p:\PP_C(\cK)\to C\).
With the lines convention, \(p_*\zeta=1\), \(p_*\zeta^2=-k\) and
\(K_{\PP_C(\cK)/C}=-2\zeta-k\). Adjunction on the root divisor gives
\[
 \deg K_{\Gamma/C}
   =\int_{\PP_C(\cK)}(3\zeta+l)(\zeta+l-k)
   =\int_C(4l-6k)=b .
\]
Each branch value contributes one to ramification on \(\Gamma\)
and three on \(Y\). Riemann--Hurwitz gives
\begin{equation}\label{eq:genera}
 g(\Gamma)=3g-2+b/2,\qquad g(Y)=6g-5+3b/2 .
\end{equation}

\subsection*{Scope of the hypotheses}
A base point of \(A\) would force a whole copy of \(Q\) into \(C\).
For generated \(A\), let \(\psi\) denote its complete linear system
map. The growth degree of \(h^0(B,A^n)\) is \(\dim\psi(B)\), by
the Hilbert polynomial of \(\psi_*\cO_B\). Thus bigness is equivalent
to \(\dim\psi(B)=5\), or \(D>0\) by the projection formula.
If \(D=0\), the calculation above would give \(b=0\) for any
regular marked curve satisfying the stated rank and transversality
conditions. For \(d=2\) the plane cubic vanishes identically.

Keep \(B,A,d\) as in Theorem~\ref{thm:main}. Its conclusions and
\eqref{eq:genera} hold for general \(F\) in a linear subspace
\(S'\subset S\) under two conditions at every \((x,z)\).
\begin{enumerate}
\item The vertical second-jet evaluation on \(S'\) is surjective.
\item For each plane \(\Pi\) through \(z\), taking the cubic term on
\(\Pi\) maps the kernel of that evaluation onto
\(\Sym^3(T_z\Pi)^*\otimes\cL_{(x,z)}\).
\end{enumerate}
Indeed, passing to the quotient \(J\) preserves surjectivity and
enlarges the kernel. Thus the two universal schemes are still kernel
bundles of dimension \(\dim S'+1\), and the pure-cube exclusion applies.
The ten second-jet conditions over \(B\times Z\) exclude the vanishing
of any second jet for general \(F\), hence also zero fibres.
Connectedness still follows using \(\mathcal I\) in the full \(\PP(V)\),
since \(\phi_F^*\cO(1)=A\) forces image dimension five.
Generic smoothness and the remaining calculations are unchanged.

\section{The embedding and the marked singularities}\label{sec:germs}

We return to the complete system. At fixed \(x\) the form \(F_x\)
can vary through all degree-\(d\) forms. We use this freedom to control
jets at two points and to vary a mixed cubic coefficient.
We make no claim here for the subsystems of Section~\ref{sec:degrees}.

\begin{proposition}\label{prop:germs}
Under the hypotheses of Theorem~\ref{thm:main}, for general \(F\)
in the complete system, \(C\to B\) is a closed immersion.
The marked surface germ has analytic type \(D_4\) off the branch
divisor and \(D_5\) on it.
\end{proposition}

\begin{proof}
\emph{Uniqueness of the marking.}
Choose coordinates \(X_0,\ldots,X_3\) placing two distinct points of
one fibre at the first two coordinate points. The second jet at each
reads the monomials in which the corresponding variable has exponent
at least \(d-2\).
The two exponents together leave degree \(4-d\), so the overlap
has size \(4,1,0\) for \(d=3\), \(d=4\), \(d\ge5\), respectively.
Thus the joint ranks are \(16,19,20\). A jet with zero first jet
and Hessian of rank at most one varies in dimension three, the
dimension of the cone of squares. In degree three the four common
monomials are
\[
 X_0^2X_1,\qquad X_0X_1^2,\qquad X_0X_1X_2,\qquad X_0X_1X_3 .
\]
The first jets kill the first two coefficients. Thus each quadratic
vanishes along the joining direction. A square with this property
involves only \(X_2,X_3\), so the pair varies in dimension at most
\(2+2=4\). The codimension for a marked pair
is therefore at least \(16-4=12\) for cubics and \(19-6=13\)
otherwise. The parameter space \(B\times((Z\times Z)\setminus\Delta_Z)\)
has dimension eleven. By~Chevalley's theorem the incidence of such
pairs has constructible image in \(S\) of dimension at most
\(\dim S-1\). Its closure is proper, so general \(F\) has no such pair.

\emph{The differential.}
For a tangent vector to \(C\) over a fixed base point, differentiating
the first jet puts the point velocity \(\xi\) in \(\cK\).
Differentiating the Hessian on two kernel vectors gives
\(\kappa(\xi,-,-)=0\), since the terms from moving the plane vanish.
A nonzero \(\xi\) would make the binary cubic a pure cube or zero.
The plane itself is recovered regularly as the kernel of a form
of constant rank, so the relative tangent space vanishes. Each nonempty
closed fibre therefore consists of one reduced point. The projection
\(i:C\to B\) is proper and quasi-finite, hence finite.
The map \(\cO_B\to i_*\cO_C\) is surjective on closed fibres and
therefore surjective by Nakayama's lemma. This proves the embedding.

\emph{Splitting the nondegenerate direction.}
Write \(f\) for the local equation of the marked fibre. Choose affine
coordinates \(u,v,w\) centred at the marking with \(\Pi=(w=0)\),
quadratic term \(\alpha w^2\), \(\alpha\ne0\), and plane cubic
\(\kappa=v(u^2+\epsilon v^2)\). Here \(\epsilon=1\) for three distinct
roots and \(\epsilon=0\) for a double root. Solve \(f_w=0\) for
\(w=w_c(u,v)=O(2)\). Translating by \(w_c\) and absorbing a unit by
its square root gives \(f=\widetilde w^2+g(u,v)\), where
\(g=f(u,v,w_c)\) has cubic term \(\kappa\).

Write \([M]f\) for the coefficient of a monomial \(M\).
In the double-root case, \(w_c(0,v)=-([wv^2]f)v^2/(2\alpha)+O(v^3)\).
Thus the coefficient along the double root \(u=0\) is
\[
 c=[v^4]g=[v^4]f-\frac{([wv^2]f)^2}{4\alpha}.
\]
\emph{The quartic along the double root.}
To show that \(c\ne0\) for general \(F\) at every such marking,
mark also the double and simple lines, in that order. Their parameter
space \(B\times((P\times_Q P)\setminus\Delta_{P/Q})\) has dimension
\(5+5+2=12\), where \(\Delta_{P/Q}\) is the relative diagonal.
At each such parameter, the nine marking equations and the three
conditions \eqref{eq:product} with the double line repeated cut out
a linear space of dimension \(\dim S-12\). Requiring a nonzero
Hessian and a nonzero cubic is open. On algebraic coordinate charts
adapted to these flags, leave the coefficient of \(u^2v\) unnormalized.
Then \(c=0\) is the equation
\[
 4([w^2]f)([v^4]f)-([wv^2]f)^2=0.
\]
Adding a multiple of the degree-\(d\) homogenization of \(wv^2\)
leaves the second jet, the plane cubic and \([v^4]f\) fixed.
It varies \([wv^2]f\) freely. The equation thus lowers the dimension
of the support in each fibre by one even for \(d=3\), when it is
the square of a linear equation up to sign. The image in \(S\)
has dimension at most \(12+(\dim S-13)=\dim S-1\), so its closure
is proper.

\emph{Analytic normal forms.}
The simple root \(v=0\) lifts to a branch \(v=u\psi(u)\) by the
implicit function theorem applied to \(g(u,ut)/u^3\) at \(t=0\).
Putting \(s=v-u\psi(u)\) gives \(g=s H(u,s)\) with
\(H=u^2+\epsilon s^2+O(3)\). Since \(sH(0,s)=g(0,s)\), the order
\(m\) of \(H(0,s)\) is two for distinct roots and three for a double
root. Splitting off the square in \(u\) gives
\(H=U_1^2+s^m\beta(s)\) with \(\beta(0)\ne0\), since the critical
shift is \(O(s^2)\) and changes the value only in order at least four.
In the coordinates \(s'=s\beta^{1/(m+1)}\) and
\(U'=U_1\beta^{-1/(2m+2)}\), the equation becomes
\(\widetilde w^2+(U')^2s'+(s')^{m+1}=0\), as claimed.
\end{proof}

\subsection*{Comparison with point-marked classes}
For the broader enumerative context, Kazarian tabulates the residual
classes of \(D_4\) and \(D_5\) for Legendre maps
\cite[p.~711]{Kazarian}.
Kerner treats a repeated direction in the Hessian kernel in
\cite[\S3.3.2.1, (71)]{Kerner} and discusses permutations of
factors of equal type and multiplicity after (79). For the point-marked classes in
\cite[Appendix C, (96) and Proposition C.1, pp.~30--31]{Kerner},
use his \(n=3,\ X=h,\ F=\lambda,\ Q=a\), with corank \(k=2\)
for \(D_4\). Here his \(F\) denotes the coefficient hyperplane
class. The two polynomials specialize to
\[
 \begin{aligned}
 D_4:\quad &8(a+h)^4a(\tfrac12a^2-ah+h^2),\\
 D_5:\quad &(a+h)^4\tfrac{4a}{6}(7a-10h)(6a^2-12ah+12h^2).
 \end{aligned}
\]
Modulo \(h^4\) these are \(\pi_*[C]\) and
\((7a-10h)\pi_*[C]=\pi_*[E_{\rm br}]\) by
\eqref{eq:push} and \eqref{eq:branch}. In fact the second expression
is \(7a-10h\) times the first even before reduction.
Kerner assumes sufficiently high degree \cite[\S1.0.2]{Kerner}.
Here the comparison is an identity of polynomials in the point and
coefficient classes. Our proof applies for every \(d\ge3\) and imposes
no condition on other singularities of a marked fibre.

\section{Examples over projective space and its blowup}\label{sec:examples}

\subsection*{Linear systems on projective space}
Take \(B=\PP^5\) and \(A=\cO(m)\), \(m\ge1\). Then \(D=m^5\)
and \(T=-6m^4\). For \(m=1\) write \(F=\sum_{i=0}^5 x_i f_i(z)\)
in homogeneous coordinates on \(B\). The six general forms \(f_i\in V\)
are independent, so \(\phi_F\) identifies \(B\) with a general
linear five-plane in \(\PP(V)\). The first row below gives the
invariants for such a linear family of cubic surfaces.
Equations \eqref{eq:g}, \eqref{eq:b} and \eqref{eq:genera} give
\[
 \begin{array}{c|rrrr}
 (m,d)&g(C)&b&g(\Gamma)&g(Y)\\ \hline
 (1,3)&689&1\,424&2\,777&6\,265\\
 (1,4)&5\,025&12\,928&21\,537&49\,537\\
 (6,4)&70\,170\,625&100\,528\,128&260\,775\,937&571\,815\,937
 \end{array}
\]

\subsection*{A big line bundle that contracts a divisor}
Let \(p:B=\operatorname{Bl}_{o}\PP^5\to\PP^5\) be the blowup of a point
with exceptional divisor \(E\). The bundle \(A=p^*\cO(1)\) is globally
generated and big, but trivial on \(E\), so it is not ample.
Since \(\lambda^5\) has degree one, \(K_B=-6\lambda+4E\) and
\(\lambda|_E=0\), we get \((D,T)=(1,-6)\). The two rows with \(m=1\)
therefore also give the invariants here. In fact \(p_*\cO_B=\cO_{\PP^5}\)
shows that the sections descend. A general section downstairs gives
a smooth surface over \(o\), so its critical curve misses \(o\).
The blowup leaves all three curves unchanged.

\subsection*{The quartic K3 example}
The last row has an additional interpretation.
For \((m,d)=(6,4)\) the hypersurface \(X_F=\{F=0\}\) is anticanonical in
\(M=\PP^5\times\PP^3\). It is smooth by Bertini. Adjunction gives
\(K_{X_F}\simeq\cO_{X_F}\). The sequence
\(0\to K_M\to\cO_M\to\cO_{X_F}\to0\) and K\"unneth give
\(H^i(X_F,\cO_{X_F})=0\) for \(0<i<7\). The divisor is ample, so
the Lefschetz hyperplane theorem gives simple connectedness.
Thus \(X_F\) is a Calabi--Yau sevenfold. At a fixed base point
the restriction ranges over all quartics, so the general fibre is
smooth. It is a K3 surface by adjunction and the cohomology sequence
of a quartic in \(\PP^3\).

\section{A character identity for the ordered cover}\label{sec:char}

Fix a transposition \(\tau\) of the slots in Theorem~\ref{thm:main}.
Over \(C^\circ\), \(\Gamma=Y/\langle\tau\rangle\) remembers the root
in the fixed slot, while \(\Delta=Y/A_3\) remembers the ordering up
to even permutation. The maps \(\Gamma\to C\) and \(\Delta\to C\)
have degrees three and two, respectively. Since \(A_3\) meets every
inertia group trivially, \(Y\to\Delta\) is an unramified triple
cover. Which holomorphic differentials on \(Y\) detect the cyclic
permutations lost on passing to \(\Delta\)?

We can compute the multiplicities from \(g(C)\) and the branch count
alone. In this section
let \(Y\to C\) be any connected \(G=S_3\)-Galois cover of smooth
projective complex curves with transposition inertia at all \(b\)
branch values. Use the same notation for its two quotients.
Write \(g=g(C)\) and let \(\Std\) be the
plane of coordinate sum zero in the permutation representation.
On \(H=\bigoplus_i H^i(Y,\QQ)[-i]\) with zero differential, use the
deck action \(\rho(\sigma)=(\sigma^{-1})^*\). The map
\[
 r_\tau:G\twoheadrightarrow G/A_3\simeq\langle\tau\rangle\hookrightarrow G
\]
sends even permutations to \(1\) and odd ones to \(\tau\).
Thus \(r_\tau^*H\) keeps the whole complex and changes its action to
\(\rho\circ r_\tau\). The pullback from \(\Delta\) is the invariant
summand \(H^{A_3}\), on which the two actions agree. Averaging in
the original action projects onto this common summand. The mapping
cone of the projection compares the two actions on the complement.

For a bounded complex \(L\) of \(G\)-equivariant rational Hodge
structures, allowing direct sums of different weights, set
\[
 \HD_G(L)=\sum_{i,p,q}(-1)^i[H^i(L)^{p,q}]u^pv^q .
\]
Here \(H^i(L)^{p,q}\) denotes the indicated summand after complexification.
The brackets denote classes in the complex representation ring of \(G\).
For \(e:r_\tau^*H\to H\), our cone has
\(\Cone(e)^i=(r_\tau^*H)^{i+1}\oplus H^i\) with \(d(a,b)=(0,e(a))\).

\begin{proposition}\label{prop:char}
For such a cover put \(M_{\Std}=2g-2+b/2\) and
\(\delta_3=[\one]+[\sgn]-[\Std]\).
Then
\[
 H^{1,0}(Y)\simeq
 \one^{\oplus g}\oplus\sgn^{\oplus(g-1+b/2)}
 \oplus\Std^{\oplus M_{\Std}}.
\]
The average \(e=\tfrac13\sum_{a\in A_3}\rho(a)\) defines an equivariant
map \(e:r_\tau^*H\to H\) with
\[
 \HD_G(H)-\HD_G(r_\tau^*H)
 =\HD_G(\Cone(e))=M_{\Std}(u+v)\delta_3 .
\]
\end{proposition}

\begin{proof}
The Chevalley--Weil multiplicities \cite{Candelori,CW} can be
read off the two quotients. On the three cosets of \(\langle\tau\rangle\)
a transposition fixes one coset and exchanges the other two. On the
two cosets of \(A_3\) it exchanges both. Thus Riemann--Hurwitz gives
\(g(\Gamma)=3g-2+b/2\) and \(g(\Delta)=2g-1+b/2\).
Invariant differentials descend across \(z=w^n\), where they
have the form \(w^{n-1}f(w^n)\,dw\). The dimensions of invariants
under \(G,A_3,\langle\tau\rangle\) are therefore \(g,g(\Delta)\)
and \(g(\Gamma)\). Since \(\Std\) has no \(A_3\)-invariants and
a one-dimensional \(\tau\)-fixed space, the multiplicities are
\(g,g(\Delta)-g,g(\Gamma)-g\). Conjugation gives the same
multiplicities in \(H^{0,1}\).

The coset identity
\(\sigma A_3=A_3r_\tau(\sigma)\) gives
\(\rho(\sigma)e=e\rho(r_\tau(\sigma))\).
The exact sequence of complexes
\(0\to H\to\Cone(e)\to(r_\tau^*H)[1]\to0\) gives the difference
of Hodge characters in the statement. The map \(e\) is the identity
in degrees zero and two. In degree one
\(P_1=(1-e)H^1(Y,\QQ)\) is the \(\Std\)-isotypic summand.
The kernel and cokernel of the degree-one map give the only
possible nonzero cohomology of the cone,
\[
 H^0(\Cone(e))\simeq r_\tau^*P_1,\qquad H^1(\Cone(e))\simeq P_1 .
\]
Both have weight one. Since \(r_\tau^*\Std\simeq\one\oplus\sgn\),
each copy contributes \(+[\one]+[\sgn]\) in degree zero and
\(-[\Std]\) in degree one, in each of the two Hodge types.
\end{proof}

In \(H^{1,0}(Y)\) the kernel of averaging over \(A_3\) consists of
\(g(\Gamma)-g(C)\) copies of \(\Std\). It complements the forms
pulled back from \(\Delta\).
Replacing \(\Std\) by \(\one\oplus\sgn\) preserves the dimension
and the trace of every transposition, but changes the trace of a
three-cycle from \(-1\) to \(2\). Thus the character of \(\delta_3\)
on \(1,(12),(123)\) is \((0,0,3)\). The difference at a three-cycle
is exactly \(3(g(\Gamma)-g(C))(u+v)\). For \((m,d)=(6,4)\)
in Section~\ref{sec:examples},
\(M_{\Std}=190\,605\,312\), giving \(571\,815\,936(u+v)\).

\subsection*{Exact checks}
The accompanying \texttt{verify\_ordered\_roots.py} uses SymPy to check
a local branch in degree three, the two-point jet counts for
\(3\le d\le8\), the split quartic coefficient, the intersection
formulas, the examples and all six character values. It also computes
the genus independently from the Euler characteristic of the Koszul
complex.

\subsection*{AI-use disclosure}
AI assisted with drafting and checking calculations.

\end{document}